\documentclass[11pt]{article}
\usepackage[margin=.95in,top=.82in,bottom=.82in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\ii}{\mathrm i}
\newcommand{\dd}{\,\mathrm d}
\title{A Gaussian Microscopic Charge Law for Side-Coupled Ising Chains with Long-Range XX Interaction}
\author{Lin Tao\\Independent Researcher, Shanghai, China\\ \small \href{mailto:teller.lin@outlook.com}{teller.lin@outlook.com}\quad ORCID: \href{https://orcid.org/0009-0004-1291-515X}{0009-0004-1291-515X}}
\date{}
\begin{document}
\maketitle
\begin{abstract}
We prove a Gaussian microscopic limit for the normalized tracial autocorrelation of a local partial-isometry charge in a resonant side-coupled Ising chain with unnormalized power-law XX interaction. For fixed \(0<\alpha\le1/2\), on the inverse square-root interaction-variance scale \(t=s/(|K|\sqrt{S_N})\), the limiting correlation is \(e^{-2s^2}\), including the logarithmic endpoint \(\alpha=1/2\). The full nearest-neighbor ZZ interaction, arbitrary bounded longitudinal pins and uniformly bounded on-site Pauli Markov jump rates remain active. A comparison with the exact diagonal XX evolution controls the coherent error by distinct spin-flip masks and the dissipative error by a same-mask signed tracial cancellation. A contractive adjoint Duhamel formula then proves the limit uniformly on compact scaled-time intervals. The observable is a local infinite-temperature charge correlation, not a long-time sector survival probability.
\end{abstract}

\section{Model and microscopic statement}
Side coupling of a transverse Ising system to a set of auxiliary spins can create local vanishing transverse fields at resonance. Ma and Song \cite[Sec.~II, Eqs.~(1)--(3),(9)]{ma} establish this mechanism for the parent Ising Hamiltonian and study its fragmented sectors. Their coherent examples concern the resonance structure and special-state dynamics. We ask a distinct local dynamical question: what happens to a tracial charge when a genuine long-range XX term has divergent interaction variance, and do bounded local Markov jumps modify its microscopic decay law? A divergent squared commutator determines a Taylor coefficient but by itself does not establish a limit for the actual interacting evolution. The theorem below gives a complete short-time comparison.

Consider two sets of \(N\) spin-\(1/2\)s, \(a,b\), arranged as an open \(N\)-site side-coupled chain. The Pauli operators are \(X_{\lambda,i},Y_{\lambda,i},Z_{\lambda,i}\), \(\lambda=a,b\). Fix real \(J,\kappa,K\) with \(K\ne0\), an exponent \(0<\alpha\le1/2\), and real pins \(h_i\) with \(|h_i|\le h_*\) uniformly in site and size. At exact resonance let
\begin{align}
 H_N&=H_{0,N}+V_N,\nonumber\\
 H_{0,N}&=K\sum_{1\le i<k\le N}|i-k|^{-\alpha}X_{a,i}X_{a,k}
       +\kappa\sum_{i=1}^N X_{a,i}(1+X_{b,i}),\label{H0}\\
 V_N&=J\sum_{i=1}^{N-1}Z_{a,i}Z_{a,i+1}
                  +\sum_{i=1}^N h_i Z_{a,i}.\label{V}
\end{align}
The long-range term has no Kac division. There is no long-range ZZ or detuning. Allow arbitrary time-independent, nonnegative, uniformly bounded rates \(0\le\gamma_{\lambda,i}^\mu\le\gamma_*\) for each on-site Hermitian unitary Pauli jump \(P_{\lambda,i}^\mu=\sigma^\mu_{\lambda,i}\), \(\mu=x,y,z\). The rate includes any multiplicity of the same local type. The adjoint GKSL generator is exactly
\begin{equation}\label{L}
 \mathcal L_N^\dagger A
   =\ii[H_N,A]+\mathcal D_N A,\qquad
 \mathcal D_N A=\sum_{\lambda,i,\mu}\gamma_{\lambda,i}^\mu
                 (P_{\lambda,i}^\mu A P_{\lambda,i}^\mu-A).
\end{equation}
The negative term is the unitary-jump anticommutator contribution. In particular the coherent case is included by setting all rates to zero. These jump types need not preserve the auxiliary X sectors under full open evolution. No collective or nonunital jump is admitted.

Let \(j=j_N\) be a central site with \(j_N/N\to1/2\). The actual local partial-isometry charge and full normalized trace are
\[
 D_j=Z_{a,j}P_{b,j}^-,\qquad P_{b,j}^-=(1-X_{b,j})/2,\quad
 \tau_N(A)=4^{-N}\operatorname{Tr}A,\qquad
 \norm A_2^2=\tau_N(A^\dagger A).
\]
Thus \(D_j^2=P_{b,j}^-\) and \(\norm{D_j}_2=1/\sqrt2\). Define
\[
 w_k=|j-k|^{-\alpha}\ (k\ne j),\quad S_N=\sum_{k\ne j}w_k^2,\qquad
 t_N(s)=\frac{s}{|K|\sqrt{S_N}},\qquad
 C_N(t)=2\tau_N((e^{t\mathcal L_N^\dagger}D_j)D_j).
\]
There is no postselection on the auxiliary chain; \(C_N(0)=1\).

\begin{theorem}\label{thm}
For all fixed \(0<\alpha\le1/2\), at \(t=t_N(s)\) the full normalized correlation satisfies
\[
 C_N(t_N(s))\longrightarrow e^{-2s^2}
\]
uniformly for \(s\) in each compact subset of \([0,\infty)\) and uniformly over the allowed pin and rate arrays. More precisely for finite \(N\) and \(t\ge0\),
\begin{equation}\label{comparison}
 \left|C_N(t)-\prod_{k\ne j}\cos(2Ktw_k)\right|
 \le C\left[t+|K|t^2\sqrt{S_N}+K^2t^3 S_N\right],
\end{equation}
with \(C\) independent of \(N,t\), pin and rate arrays or \(\kappa\), depending only on the fixed local \(J,h_*,\gamma_*\). For all rates zero, the cubic term can be omitted and the estimate holds for signed time with \(t\) replaced by \(|t|\) on the right.
\end{theorem}

The comparison is finite-dimensional and does not require a thermodynamic limit of the unnormalized Hamiltonian. It is informative on the scale above, not necessarily for fixed nonshrinking time. In particular the open dynamics is not approximated by one of the auxiliary-spin sectors.

\section{Exact diagonal comparison and distinct coherent masks}
Use the product X basis with entries \((x,b)\in\{-1,1\}^{2N}\), choosing phases so that each \(Z_{a,i}\) flips \(x_i\) with coefficient one. Write \(x^S\) for the configuration with a finite subset \(S\) flipped, and \(p_j(b)=\mathbf1_{\{b_j=-1\}}\). Suppress the index \(N\) on the Hamiltonians for the proof. The diagonal energy of \eqref{H0} is
\[
 \mathcal E(x,b)=K\sum_{i<k}|i-k|^{-\alpha}x_ix_k
                       +\kappa\sum_i x_i(1+b_i).
\]
The exact comparison observable \(O(\sigma)=e^{\ii\sigma H_0}D_je^{-\ii\sigma H_0}\) acts by
\begin{equation}\label{phase}
 O(\sigma)|x,b\rangle=p_j(b)e^{\ii\sigma\Phi(x)}|x^{\{j\}},b\rangle,
 \qquad \Phi(x)=-2Kx_j\sum_{k\ne j}w_kx_k.
\end{equation}
Indeed the diagonal energy change from flipping \(j\) contains \(-2\kappa x_j(1+b_j)\), which is exactly zero on the \(p_j=1\) support; on the other support the matrix element itself vanishes. This is the true resonance cancellation. Averaging the product \(O(t)D_j\) in the full trace, the auxiliary projector average \(1/2\) cancels the prefactor two. Conditional on \(x_j\), all the \(x_k\) are independent symmetric signs, hence
\begin{equation}\label{product}
 2\tau_N(O(t)D_j)=\prod_{k\ne j}\cos(2Ktw_k).
\end{equation}
Correspondingly the second derivative at zero is \(-4K^2S_N\). In the actual physical convention \([X,Z]=-2\ii Y\),
\[
 [H_{XX},D_j]=-2\ii K Y_{a,j}P_{b,j}^-\sum_{k\ne j}w_kX_{a,k},
 \qquad \norm{[H_{XX},D_j]}_2^2=2K^2S_N .
\]
The local terms of \eqref{V} commute with \(D_j\), as does the resonant transverse term. Nevertheless the full interacting evolution is not given by the product \eqref{product}. We now bound its comparison error.

For a singleton or a nearest-neighbor pair \(S\), put \(F_S=\prod_{i\in S}Z_{a,i}\), with coefficient \(v_S=h_i\) for a singleton or \(J\) for a pair. From \eqref{phase},
\begin{equation}\label{mask}
 [F_S,O(\sigma)]|x,b\rangle
 =p_j(b)\left(e^{\ii\sigma\Phi(x)}-e^{\ii\sigma\Phi(x^S)}\right)
              |x^{S\triangle\{j\}},b\rangle ,
\end{equation}
where \(\triangle\) is symmetric difference. Distinct \(S\) give distinct output rows in each basis column, even when the coefficients depend on all spins. Their normalized Hilbert--Schmidt inner products vanish exactly. In particular the commutator of \eqref{V} has the exact sum-of-squares norm
\[
 \norm{[V,O(\sigma)]}_2^2=
  \sum_S v_S^2\,4^{-N}\sum_{x,b}p_j(b)
       |e^{\ii\sigma\Phi(x)}-e^{\ii\sigma\Phi(x^S)}|^2 .
\]
At most one singleton and two bonds contain \(j\); for these the difference is bounded by two, so their total contribution is bounded by \(2(h_*^2+2J^2)\). For other sets, flipping \(S\) changes the phase by
\[
 \Phi(x^S)-\Phi(x)=4Kx_j\sum_{k\in S}w_kx_k .
\]
Using \(|e^{\ii u}-e^{\ii v}|\le |u-v|\) and the independent tracial signs, the average squared phase difference contributes at most \(8K^2\sigma^2v_S^2\sum_{k\in S}w_k^2\) per set; the factor \(1/2\) comes from \(p_j\). Each site belongs to at most two bonds and one pin. Therefore
\begin{equation}\label{comm}
 \norm{[V,O(\sigma)]}_2\le C_{\rm loc}(1+|K\sigma|\sqrt{S_N}),
\end{equation}
with \(C_{\rm loc}\le C\sqrt{h_*^2+2J^2}\). This estimate uses orthogonality of the actual flip masks rather than the extensive operator norm of \(V\).

\section{Same-mask cancellation of local dissipation}
The dissipator in \eqref{L} requires a different argument: distant local conjugations can all have the same matrix row and do \emph{not} obey the coherent orthogonality above. We first compute the true conjugations.

In the X basis, \(X|x\rangle=x|x\rangle\), \(Z|x\rangle=|-x\rangle\) and \(Y|x\rangle=-\ii x|-x\rangle\). For \(a\)-chain \(X\) away from \(j\), the two unchanged diagonal signs multiply to one, so conjugation leaves \(O\) unchanged. Every \(b\)-chain \(X\) commutes with \(O\), and \(b\)-chain \(Z,Y\) away from \(j\) do as well: \(p_j\) and \(\Phi\) are unaffected by those \(b\)-flips. The \(Y\) phases cancel since \(O\) preserves \(b\). At \(b,j\), \(Z,Y\) exchange \(p_j\) and \(1-p_j\), leaving the phase in \eqref{phase} unchanged. This is a bounded local effect, not conservation of the \(b_j\) sector under open dynamics. The three \(a,j\) conjugations also have norm difference at most \(2\norm{O(\sigma)}_2=\sqrt2\). Their total contribution, together with the \(b,j\) terms, is bounded by \(C\gamma_*\).

For \(k\ne j\), both \(a\)-chain \(Z_k\) and \(Y_k\) conjugation map \((x,b)\) to \((x^{\{j\}},b)\), with coefficient \(p_j e^{\ii\sigma\Phi(x^{\{k\}})}\). In the \(Y\) case the first phase \(-\ii x_k\) and return phase \(+\ii x_k\) cancel since \(O\) flips only \(j\). Put
\[
 r_k=\gamma_{a,k}^z+\gamma_{a,k}^y,\qquad
 \Delta_k(x)=4Kx_jw_kx_k,\qquad 0\le r_k\le2\gamma_*.
\]
The whole extensive distant dissipative contribution thus has \emph{one} output mask \(j\) and column coefficient
\begin{equation}\label{same}
 p_j(b)e^{\ii\sigma\Phi(x)}
       \sum_{k\ne j}r_k(e^{\ii\sigma\Delta_k(x)}-1).
\end{equation}
The common modulus-one phase can be factored from the sum. In particular the individual terms cannot be estimated as orthogonal matrices.

For every real \(z\), integrating the derivative of the exponential twice gives
\[
 |e^{\ii z}-1-\ii z|\le z^2/2 .
\]
Consequently the sum in \eqref{same} is exactly a linear signed sum plus a controlled remainder:
\[
 4\ii K\sigma x_j\sum_{k\ne j}r_kw_kx_k+\mathcal E_\sigma(x),
 \qquad |\mathcal E_\sigma(x)|\le8K^2\sigma^2\sum_{k\ne j}r_kw_k^2
                              \le16\gamma_*K^2\sigma^2 S_N .
\]
The HS norm of the linear term, including \(p_j\), is computed in the actual trace:
\[
 \frac{4|K\sigma|}{\sqrt2}\left(\sum_{k\ne j}r_k^2 w_k^2\right)^{1/2}
 \le4\sqrt2\,\gamma_*|K\sigma|\sqrt{S_N}.
\]
Here the cross terms vanish by averaging the independent symmetric \(x_k\), conditional on \(x_j\); the modulus-one factor in \eqref{same} causes no change. This cancellation would be lost by summing absolute values over sites. The remainder is bounded in HS by its pointwise bound, and we have proved
\begin{equation}\label{diss}
 \norm{\mathcal D_N O(\sigma)}_2
 \le C\gamma_*(1+|K\sigma|\sqrt{S_N}+K^2\sigma^2 S_N).
\end{equation}
The bound is uniform over all rates and sizes, without assuming a small phase in the elementary Taylor inequality. The extensive coherent and dissipative interactions thus require two separate estimates, \eqref{comm} and \eqref{diss}, on the same exact comparison observable.

\section{Contractive variation of constants and Gaussian limit}
For arbitrary operator \(A\), the Hamiltonian commutator has zero real HS quadratic form. Each Hermitian unitary \(P\) has the exact identity
\[
 \operatorname{Re}\tau_N\bigl(A^\dagger(PAP-A)\bigr)
      =-\tfrac12\norm{[P,A]}_2^2
\]
by trace cyclicity and \(P^2=I\). Thus with \(T_H(t)=e^{t\mathcal L_N^\dagger}\),
\[
 \frac{\dd}{\dd t}\norm{T_H(t)A}_2^2
   =-\sum_{\lambda,i,\mu}\gamma_{\lambda,i}^\mu
            \norm{[P_{\lambda,i}^\mu,T_H(t)A]}_2^2\le0 .
\]
The true full adjoint propagator is an HS contraction for all \(t\ge0\), uniformly in its extensive generator norm. For each finite \(N\), differentiating \(T_H(t-\sigma)O(\sigma)\) and integrating gives the exact formula
\[
 T_H(t)D_j-O(t)=\int_0^t T_H(t-\sigma)
           \{\ii[V,O(\sigma)]+\mathcal D_N O(\sigma)\}\dd\sigma .
\]
Contraction, \eqref{comm} and \eqref{diss} imply
\begin{align*}
 \norm{T_H(t)D_j-O(t)}_2
 &\le C\int_0^t(1+|K|\sigma\sqrt{S_N}+K^2\sigma^2S_N)\dd\sigma\\
 &\le C'(t+|K|t^2\sqrt{S_N}+K^2t^3 S_N).
\end{align*}
Trace Cauchy--Schwarz multiplies this difference by \(2\norm{D_j}_2=\sqrt2\), which together with \eqref{product} proves \eqref{comparison}. In the coherent case the dissipative estimate is absent, so the cubic term is omitted. Then unitary HS isometry also gives the same bound for negative time by reversing the integral, not by invoking inverse-time contractivity for an open semigroup.

For a central site the unnormalized interaction variance is
\[
 S_N=\sum_{r=1}^{j-1}r^{-2\alpha}+\sum_{r=1}^{N-j}r^{-2\alpha}
 \sim\frac{2^{2\alpha}}{1-2\alpha}N^{1-2\alpha}\quad(0<\alpha<1/2),
\]
whereas \(S_N=2\log N+O(1)\) at \(\alpha=1/2\) by elementary integral comparison. Thus \(S_N\to\infty\) throughout. At \(t=t_N(s)\) the comparison error in \eqref{comparison} is bounded by \(C(s+s^2+s^3)/(|K|\sqrt{S_N})\). For bounded \(s\), put
\[
 z_k=2s\,\operatorname{sgn}(K)w_k/\sqrt{S_N}.
\]
The largest \(|z_k|\) tends to zero uniformly. For all large \(N\) the cosines are positive, and \(\log\cos z=-z^2/2+O(z^4)\) on \(|z|\le1/2\). Hence
\[
 \sum_{k\ne j}\log\cos z_k
 =-2s^2+O\left(\frac{s^4}{S_N^2}\sum_{k\ne j}w_k^4\right)
 =-2s^2+O(s^4/S_N),
\]
since \(0<w_k\le1\). Exponentiating and applying the actual full dynamical comparison proves Theorem~\ref{thm}, uniformly in each compact scaled-time interval. The physical scale is proportional to \(N^{\alpha-1/2}/|K|\) for \(\alpha<1/2\) and \(1/(|K|\sqrt{2\log N})\) at the endpoint. No restriction on the number of nonzero bounded local rates has been imposed.

\section{Scope of the microscopic law}
On the actual divergent-variance time scale, the true tracial local charge changes by order one (at \(s=1\) its value tends to \(e^{-2}\)). Nearest-neighbor Ising interactions, bounded longitudinal pins and bounded on-site Pauli jumps do not change the limiting profile. This is a statement about a particular local charge correlation at microscopic time in the full tracial state. It does not establish irreversible relaxation, preservation of strong symmetry under dissipation, survival of a Krylov sector, all-state fidelity, scar stability, or an avalanche or long-time thermalization law. Long-range ZZ, nonunital or collective jumps, active cooling, growing jump rates, \(\alpha>1/2\), detuning and Kac normalization are outside the model. Neither a hardware claim nor a fixed-nonshrinking-time theorem follows.

\section*{Use of AI}
This work was developed under the author's direction with extensive assistance from generative AI in mathematical research and manuscript preparation.


\begin{thebibliography}{9}
\bibitem{ma} E.\ S.\ Ma and Z.\ Song,
\emph{Hilbert space fragmentation in quantum Ising systems induced by side coupling},
arXiv:2604.03026 (2026), \url{https://arxiv.org/abs/2604.03026}.
\end{thebibliography}
\end{document}